\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.98in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Prescribed Occupancies and Large Gaps in Prime Rotations},pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\fr}[1]{\langle #1\rangle}
\newcommand{\dist}[1]{\lVert #1\rVert_{\R/\Z}}

\allowdisplaybreaks
\title{\vspace{-1.5em}Prescribed Occupancies and Large Gaps\\in Prime Rotations}
\author{Zhongpai Gao}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Place the first $N$ prime multiples of the golden ratio on a circle
and measure distances in mean spacings. How often does an empty
stretch of length ten lead into a short interval containing exactly
two points? For every fixed $0<s\le1$, a fraction at least $c_*s^{54}$
of starting positions have this property with interval length $s$,
once $N$ is sufficiently large. The same constant works for all
these lengths. We can even require the two points to be separated
by a fixed fraction of $s$. We give bounds for every positive count
and every fixed preceding length, for a class of multipliers that
includes all badly approximable numbers. The proof adapts OpenAI's
sieve for large prime gaps. We also give a one-sided test for the
exponential gap law and locate the prime correlations still needed
to prove it.
\end{abstract}

\section{How often does a long gap lead to a cluster?}

Mark the points $x_p=N\{p\alpha\}$ for the first $N$ primes on a
circle of circumference $N$. Here braces denote fractional part.
The mean spacing is one. With $U$ uniform on the circle, write
\[
 Q=p_N,\qquad
 X_A=\#\{p\le Q:p\text{ prime},\ x_p\in U+A\bmod N\}.
\]
We call a bounded finite union of half-open intervals in $\R$ a
window. All windows use the same $U$. For large $N$, $\E X_A=|A|$.
Fix $\alpha$ such that for some $c>0$ and $0\le\kappa<1$,
\begin{equation}\label{bad}
 q\dist{q\alpha}\ge c(\log(2q))^{-\kappa}\qquad(q=1,2,\ldots).
\end{equation}
Here $\dist{x}$ is distance to the nearest integer.
The case $\kappa=0$ means bad approximability. For the golden
ratio we can subtract one and use $\alpha=(\sqrt5-1)/2$.
If $b$ is the nearest integer to $q\alpha$ and $\alpha'$ is the
conjugate, then $(q\alpha-b)(q\alpha'-b)=b^2+qb-q^2$ is a nonzero
integer and $|q\alpha'-b|\le3q$. Thus $c=1/3$ works.

\begin{theorem}\label{main}
Assume \eqref{bad}. For any fixed $a\ge0$ and integer $m\ge1$
there are $k$ and $c_*>0$ such that for every fixed $0<s\le1$,
\begin{equation}\label{power}
 \liminf_{N\to\infty}\Prob(X_{[-a,0)}=0,\ X_{[0,s)}=m)
 \ \ge\ c_*s^k .
\end{equation}
One may take $k=1,54,41588$ for $m=1,2,3$, respectively.
In general $k\le C e^{4m}$ for an absolute $C$. The bound remains
valid if the $m$ points stay at least $\eta s$ apart and away from
both ends, with the next $\eta s$ units also empty. Here $c_*,\eta>0$
may depend on $a,m,k,\alpha$. The sample size may depend on $s$.

For every fixed window $A$ of positive length and integer $m\ge0$,
$\liminf_N\Prob(X_A=m)>0$. For disjoint windows $I,J$ of
positive length and any fixed $r\ge1$,
\begin{equation}\label{joint}
 \liminf_N\Prob(X_I=0,\ X_J\ge r)>0 .
\end{equation}
\end{theorem}

For example, the Poisson prediction in \eqref{power} for $m=2$
is $e^{-a-s}s^2/2$. The exponent 54 comes from a sieve dimension.
The loss occurs in finding at least two points. Sliding the window
to keep exactly two costs no further power of $s$.

\begin{corollary}\label{gaps}
Write $y_1,\ldots,y_N$ for the prime points in clockwise order,
with $y_{i+N}=y_i+N$. For fixed $a\ge0$ and $m\ge1$, with $k$
as in \eqref{power}, every fixed $0<s\le1$ satisfies
\[
 \liminf_{N\to\infty}\frac1N
 \#\{1\le i\le N:y_i-y_{i-1}>a,\ y_{i+m-1}-y_i<s\}
 \ \ge\ c_*s^{k-1}.
\]
\end{corollary}
\begin{proof}
On the event in \eqref{power}, let $y_i$ be the first point in
the second window. Its predecessor is before $U-a$, and the $m$th
point is before $U+s$. A given $y_i$ accounts for at most $s$
units of starting length. Divide the total length by $sN$.
\end{proof}
This counts gaps by their starting points. Even a few very long
gaps cannot by themselves supply the required proportion.

\paragraph{Related results.}
Hauke \cite[Theorem 1 and p.~4]{Hauke} proves Poisson correlations
for rotations along certain rough integers. He conjectures the
same for prime multiples of any badly approximable number.
Our earlier work \cite[Section 10]{B} treats upper bounds and
the prediction for pairs. We prove the estimates used here
independently. We obtain neither the exact count probabilities
nor the conjectured gap law.

For ordinary intervals of integers, Freiberg \cite{F} studied
prescribed prime counts, and Mastrostefano \cite{M} obtained a
positive proportion for length $\lambda\log n$ with $\lambda$
sufficiently small in terms of the count. Sono
\cite[Corollary 1.2]{Sono} gives explicit dependence on $\lambda$
for sufficiently large counts. Our intervals move around a circle.
Two nearby points may come from integers almost $Q$ apart.

OpenAI \cite{O} proves positive lower density for consecutive
prime gaps exceeding any fixed multiple of the mean. We use its
cancellation between adjacent subset sizes to make one window
empty. A single subset size from the Maynard--Polymath sieve
\cite{May,Poly} makes a second window crowded. The shift range in
\cite[Proposition 5.1]{O} is only a power of $\log Q$.
Sections~\ref{arith}--\ref{average} handle the full range and
average the local factors over the rotation. Section~\ref{short}
shows why sliding from a crowd to an exact count costs no extra
power of $s$. Sections~\ref{empty}--\ref{test} isolate a
one-sided estimate that would give the Poisson law. The appendix
explains a limitation of the sieve weights.

\section{How the two windows work}\label{weights}

We assign more weight to starting positions that meet our two
requirements. The mean count under these weights should be close
to zero in the first window and large in the second. To return to
ordinary starting positions we also need a bound on the second
moment of the weight. Sections
\ref{arith} and \ref{average} prove the formulas below. For
$1\le n\le Q$ put $x_n=N\{n\alpha\}$, now allowing composite
indices as well. Fix $0<\tau<1/4$ and $L=\log Q$. Call every integer $n$ with $1\le n\le Q$ and
$x_n\in U+A$ a candidate in $A$, and denote the set by $C_A$.
Given a finite list of distinct candidates $\mathbf n=(n_1,\ldots,n_j)$,
define
\[
 D_F(\mathbf n)=\sum_{d_i\mid n_i}\mu(d_1)\cdots\mu(d_j)
   F\left(\frac{\log d_1}{L},\ldots,\frac{\log d_j}{L}\right).
\]
The divisors are positive and $\mu$ is the M\"obius function.
Use a real scalar $f_0$ and real symmetric smooth functions
$f_j$ compactly supported in
$\{t_i>0:\sum t_i<\tau\}$, $1\le j\le k$. Put
\[
 F_j(v)=\int_{t_i\ge v_i\ (\forall i)} f_j(t)\,dt,\qquad
 F_0=f_0,\qquad
 Z_A=\sum_{j=0}^k\ \sum_{\substack{S\subset C_A\\|S|=j}}D_{F_j}(S).
\]
Symmetry permits unordered subsets. The empty subset contributes
$f_0$. Write $Tf(t)=\int_0^\infty f(t,u)\,du$ and $f_{k+1}=0$.

\begin{lemma}\label{moments}
For a fixed family and $\lambda=|A|$, let
\[
 w_A=\sum_{j=0}^k\frac{\lambda^j}{j!}\|f_j\|_2^2,\qquad
 v_A=\lambda\sum_{j=0}^k\frac{\lambda^j}{j!}\|f_j+Tf_{j+1}\|_2^2 .
\]
The norms are on nonnegative orthants, with absolute value for scalars.
Then $\E Z_A\to f_0$, $\E Z_A^2\to w_A$ and $\E Z_A^2 X_A\to v_A$.
For disjoint windows take families with $w_I,w_J>0$ and possibly
different cutoffs $\tau_I+\tau_J<1/4$. Put
$W=Z_I^2Z_J^2/(w_Iw_J)$. We have
\begin{align*}
 \E W&\to1,& \E WX_I&\to v_I/w_I,& \E WX_J&\to v_J/w_J,\\
 \limsup \E W^2&<\infty,& \limsup \E WX_J^2&\le C_J .
\end{align*}
Only the last bound must be independent of the family on $I$.
\end{lemma}

\subsection{An empty window and a crowded one}

For the qualitative conclusions we can use $\tau_I=\tau_J=1/10$.
For any fixed positive $\lambda$, the ratio $v_A/w_A$ can be made
arbitrarily small by the alternating families of
\cite[Proposition 4.2]{O}. That argument works for any $\tau>0$.
We give both choices here to clarify the order of limits.

For any $\theta>0$ and $0<\beta<\gamma<\tau$ choose a nonnegative
smooth $g$ compactly supported in $(0,\infty)$ with
\[
 \int g^2=1,\qquad \int g=\sqrt\theta,\qquad \int u g(u)^2\,du<\beta.
\]
Indeed take a smooth cutoff of $1/u$ equal to it on $[1,R]$,
between 0 and $1/u$ and supported in $[1/2,2R]$. Normalize its
$L^2$ norm to one, obtaining $g_0$. The dilation
$g(u)=c^{-1/2}g_0(u/c)$ with $c=\theta/(\int g_0)^2$ makes the last
integral at most $\theta\log(4R)/(\log R)^2$. Fix $R$ large enough.

Let $0\le\chi\le1$ be smooth, equal to one up to $\beta$ and
zero from $\gamma$ onwards. With $S_j=\sum t_i$ set
\[
 P_j(t)=k^{j/2}\prod_{i=1}^j g(kt_i),\quad
 B_j=P_j\chi(S_j),\quad a_j=\lambda^j/j!.
\]
Uniformly for $j\le k$, $\|B_j\|_2^2=1+O_g(1/k)$, and for
$j<k$,
\begin{equation}\label{cut}
 \|\sqrt k\,TB_{j+1}-\sqrt\theta\, B_j\|_2=O_g(k^{-1/2}).
\end{equation}
Under density $P_j^2$, $S_j$ has mean at most $\int u g^2<\beta$
and variance $O_g(1/k)$. If $M$ bounds the support of $g$, then
$S_j\le\beta-M/k$ except on a set of probability $O_g(1/k)$.
There all cutoffs in the integral in \eqref{cut} equal one.
On the exceptional set the difference after removing $P_j$ is
at most $2\sqrt\theta$. Constants here may depend on the fixed cutoffs.

To crowd $J$, take only $f_k=B_k$ nonzero. Then
\[
 \frac{v_J}{w_J}
 =|J|+k\,\frac{\|TB_k\|_2^2}{\|B_k\|_2^2}\longrightarrow |J|+\theta .
\]
To empty $I$, use $\theta=\lambda=|I|$, $l=\lfloor\sqrt{k}\rfloor$
and $f_j=(-1)^j B_j/\sqrt{l a_j}$ on $k-l<j\le k$, zero
elsewhere. Then $w_I\to1$. For two successive active indices,
$\sqrt{la_j}(f_j+Tf_{j+1})$ has norm at most
$|1-\sqrt{(j+1)/k}|+O_g(k^{-1/2})$ by \eqref{cut}.
At $j=k$ only $f_k$ remains, contributing $O_g(1/l)$
to $v_I/\lambda$. At $j=k-l$ only the integral remains,
contributing $(k-l+1)\|TB_{k-l+1}\|_2^2/(\lambda l)=O_g(1/l)$.
Thus $v_I/w_I\to0$. These limits only select finite families.
No dimension grows with $Q$. In particular this construction
works for every fixed positive cutoff, however small. The active
degrees exclude zero for large $k$, so $f_0=0$.

\subsection{Removing the weights and sliding}

Fix the desired threshold $r$ in \eqref{joint}. First choose the
family on $J$ with $v_J/w_J>r+2$, and fix $C_J\ge1$ from
Lemma~\ref{moments}. This is possible by choosing $\theta>r+2$
and then fixing $k$ large enough on $J$. Next choose the family on $I$ with
$v_I/w_I<1/(4C_J)$. Since
\[
 \E[WX_J]\le r\E W+
 (\E WX_J^2)^{1/2}\big(\E[W\ind_{X_J\ge r}]\big)^{1/2},
\]
the last weighted probability has limit inferior at least $1/C_J$.
Subtracting $\E[W\ind_{X_I>0}]\le\E[WX_I]$ leaves a positive
lower bound. Cauchy--Schwarz in the form
$(\E[W\ind_E])^2\le\E W^2\,\Prob(E)$ proves \eqref{joint}.

For the assertion about a general window in Theorem~\ref{main}, take $I=A$, $J=A+D$
with $D$ larger than the diameter of $A$, and $r=m+1$. For $m=0$
we are done. Otherwise slide from $A$ to $A+D$. Outside a set of
translations of probability $O_{A,D}(\delta)+o(1)$, any two
boundary crossings during this slide are more than $\delta$
apart. We prove this assertion at the end of Section~\ref{average}.
Choose $\delta>0$ small after fixing the positive lower bound in
\eqref{joint}. With positive probability the count starts at zero,
ends above $m$ and takes unit steps separated by at least $\delta$.
It must equal $m$ for at least $\delta$ units of time. Finally
\[
 D\Prob(X_A=m)=\E\int_0^D\ind_{\{X_{A+t}=m\}}\,dt
\]
by translation invariance. This proves the claim.

\section{Divisor sums at widely separated integers}\label{arith}

We extend the calculation in \cite[Section 5]{O} to shifts of size
$Q$. Two changes matter. The interval on which all the integers
lie in $[1,Q]$ can be short, and a difference of shifts may have
many prime factors. Both errors below are absolute.

Take distinct integer offsets $h_1=0,h_2,\ldots,h_t$ of magnitude
at most $Q$, and call $n+h_i$ site $i$. Form a product $D$ of a
fixed number of sums $D_F$, each on a list of different sites.
A site may occur in several lists. Use smooth functions on the
closed orthants with smooth compact extensions, each supported
there in $\sum v_i\le\rho_F$. Let $\sigma=\sum_F\rho_F$.
Either all sites occur, or exactly one is omitted and required
to be prime. Write $b=0$ or $1$ respectively, and let $P$ be
$1$ or the indicator of that prime condition. Define
\[
 \ell(x)=\big(1-\max_i x_i+\min_i x_i\big)_+,\qquad
 \Sg(h)=\prod_p\frac{1-\nu_p(h)/p}{(1-1/p)^t},
 \quad \nu_p(h)=\#\{h_i\bmod p\}.
\]
Here $x_1=0$. For $\sigma<1$ if $b=0$, or $\sigma<1/2$ if $b=1$,
we claim uniformly that
\begin{equation}\label{uniform}
 \sum_{1\le n+h_i\le Q\ (\forall i)} P D
  =\frac Q{L^t}\left(\ell(h/Q)\Sg(h)\,\mathcal C+o(1)\right).
\end{equation}
The constant depends on the functions and their lists of sites,
not on the numerical offsets. It factors across groups of functions
that share no sites. We first prove the formula and then describe
how to read off the constants needed here.

\subsection{Arithmetic progressions}

Expand the divisor sums. The product of all divisors is at most
$Q^\sigma$. For a compatible system of congruences the Chinese
remainder theorem gives one residue class modulo the least common
multiple $q$. In the unmarked case use its density $1/q$ times
$Q\ell(h/Q)$. The rounding cost is $O(Q^\sigma L^{O(1)})$,
by summing over divisor tuples (sum reciprocals in all but one
coordinate). In the marked case the same error covers non-reduced
classes of the prime variable, since a prime in such a class
divides $q$. For a reduced class use $1/\varphi(q)$ times the
integral of $1/\log x$ over the permitted interval of the prime
variable above 2. This integral is independent of the divisors
and equals $Q\ell(h/Q)/L+O(Q/L^2)$ uniformly.

Indeed let $E(q)$ be the maximal error for prime counts up to
any endpoint at most $Q$ in reduced classes, with this integral
main term. Bombieri--Vinogradov \cite[pp.~1--3]{BV} and partial
summation give $\sum_{q\le Q^\sigma} E(q)\ll_A QL^{-A}$ for
every fixed $A$ when $\sigma<1/2$. Removing prime powers costs
at most $O(Q^{1/2+\sigma} L^2)$ in total. If there are $M$
divisor coordinates, a squarefree $q$ arises at most
$2^{M\omega(q)}$ times, where $\omega$ counts distinct prime
factors. Cauchy--Schwarz absorbs the multiplicity, since
$E(q)\ll Q2^{\omega(q)}/q$ and
$\prod_{p\le Q}(1+2^{2M+1}/p)\ll L^{O_M(1)}$.
Taking differences of two endpoints costs only a factor of two.

\subsection{The density after summing over divisors}

Label the divisor coordinates by $\gamma$, with $M_i$ the set
of coordinates at site $i$. Use Fourier inversion in the form
\[
 F(v)=\int\widehat F(u)\exp(-\textstyle\sum_\gamma w_\gamma v_\gamma)\,du,
 \qquad w_\gamma=1+iu_\gamma,\quad z_\gamma=w_\gamma/L .
\]
Here each transform uses only its own coordinates and is rapidly
decreasing, by extending $e^{\sum v_\gamma}F(v)$ smoothly with
compact support. Write $z_S=\sum_{\gamma\in S}z_\gamma$ and
similarly for $w_S$. After inversion the divisor sum of the densities
has Euler factor
\[
 1+\sum_{S\ne\varnothing\ \mathrm{allowed}}
              \frac{(-1)^{|S|}p^{-z_S}}{p-b}.
\]
A subset of coordinates is allowed if its offsets agree modulo $p$
and, when $b=1$, differ from the marked offset modulo $p$.
Absolute convergence follows by bounding the product of absolute
sums by $\zeta(1+1/L)^{O_M(1)}$.
Extract the product
\[
 \prod_{i:M_i\ne\varnothing}
 \prod_{\varnothing\ne S\subset M_i}
             \zeta(1+z_S)^{(-1)^{|S|}} .
\]
At zero, each allowed residue class contributes $-1/(p-b)$ by
inclusion-exclusion. Thus the original factor there is
$(p-\nu_p)/(p-b)$, and the extracted factor is $(1-1/p)^{t-b}$.
The remainder at zero is exactly the local factor of $\Sg(h)$.

For $p\nmid\Delta=\prod_{i<j}|h_i-h_j|$ the terms of order $1/p$
match, so the remaining factor is $1+O_M(p^{-2})$ with first
derivatives $O_M(p^{-2}\log p)$ on $\Re z_\gamma\ge0$.
For $p\mid\Delta$ both bounds hold with $p^{-1}$ in place of
$p^{-2}$. Since $\log\Delta=O_t(L)$, splitting at $p=L$
gives $\sum_{p\mid\Delta}\log p/p=O_t(\log L)$ and the product
of the factor bounds is $(\log L)^{O_M(1)}$. Telescoping on
$\max|u_\gamma|\le\sqrt L$ gives an absolute error
$O(L^{-1/2}(\log L)^{O_M(1)})$ in replacing the remaining
product by $\Sg(h)$. This works even when a local factor vanishes.
Outside this box rapid decay beats any fixed power of $L$.

By the Laurent expansion at one, the extracted product on the box
is $L^{-(t-b)}(1+O_M(L^{-1/2}))$ times
\[
 \mathcal K(w)=
 \prod_{i:M_i\ne\varnothing}\ 
 \prod_{\varnothing\ne S\subset M_i}w_S^{(-1)^{|S|+1}}.
\]
This has at most polynomial growth since $\Re w_S\ge1$.
Integrating against the product of transforms gives
$\mathcal C=\int\mathcal K(w)\prod_F\widehat F\,du$.
This proves \eqref{uniform}, including the claimed factorization.
With only a prime mark the empty product is one.

When a site occurs once its factor is $w$, giving a negative
derivative at zero. When it occurs twice the factor is
$ww'/(w+w')$. Write the reciprocal as
$\int_0^\infty e^{-(w+w')v}\,dv$. Thus if no site occurs more
than twice, take one negative derivative in each coordinate of
each function. Set the single coordinates to zero and integrate
each repeated pair over one common nonnegative variable. In
particular, the mixed derivative of $F_j$ with these signs is $f_j$.

\section{Averaging over rotations}\label{average}

\subsection{How the offsets are distributed}

Put $Y=Q/N\sim L$ and $u(h)=N\fr{h\alpha}$, where the brackets
select the representative in $[-1/2,1/2)$. For a fixed bounded
rectangle $B$, any $d\ge1$ and any residue $a$, we have
\begin{equation}\label{box}
 \#\{h\equiv a\bmod d:(h/Q,u(h))\in B\}
 =Y|B|/d+O_{\alpha,B}\big(Y^{(1+\kappa)/2}\big).
\end{equation}
Indeed the points in the rectangle for large $N$ come from a
translate of $(dj/Q,N(dj\alpha-m))$, $j,m\in\Z$, of covolume $d/Y$.
For $0<|dj|\le Q$ the absolute product of coordinates is
$\gg_\alpha 1/(YL^\kappa)$ by \eqref{bad}. Other nonzero vectors
have length at least one. Slice along a shortest vector of length
$\eta$. Completing it to a basis and reducing the second vector
along the first gives line spacing $s=d/(Y\eta)\ge\sqrt3\eta/2$.
There are $O_B(1+1/s)$ lines, each with count equal to section
length divided by $\eta$ up to $O(1)$. The section lengths have
bounded variation, so their sum differs from $|B|/s$ by $O_B(1)$.
This gives \eqref{box}. Only for fixed $d$ do we need an asymptotic.

For $h_1=0$, the other $t-1$ pairs $(h_i/Q,u(h_i))$ therefore
approach Lebesgue measure under counting divided by $Y^{t-1}$.
We claim this remains true on distinct tuples with weight $\Sg(h)$,
against any bounded, compactly supported Riemann integrable test
with $|h_i/Q|\le1$. For a product over $p\le z$ this follows
from \eqref{box} and the Chinese remainder theorem. Indeed $\nu_p$
is unchanged by a common translation, so its average with the
first residue fixed equals its average over independent uniform
residues. The expected fraction of missing classes is $(1-1/p)^t$.
Coincidences cost $O_z(1/Y)$ for the finite product.

Here is the tail argument for $t\ge2$. Take independent offsets
$h_2,\ldots,h_t$ uniformly from a common enclosing box of positive
area, with $|h_i|\le Q$. Set $\xi=Y^{-(1-\kappa)/2}$. Freezing one
offset and counting the other by \eqref{box} gives
\[
 \Prob(d\mid h_i-h_j)\ll 1/d+\xi,
\]
also for a pair containing the fixed offset. For $p>z>2t$ the
absolute logarithm of a local factor is
$O_t(p^{-2}+p^{-1}\ind_{p\mid\Delta})$. On distinct tuples
$p>L^2$ cost $O_t(1/L)$ in total by the bound on $\log\Delta$.
For $z<p\le L^2$ the expected cost is at most a constant times
\[
 \sum_{p>z}p^{-2}+\xi\sum_{p\le L^2}1/p
 \ll 1/z+\xi\log\log L .
\]
The factor $1/p$ on the counting error is essential here.

Both the full and the truncated products have bounded second
moments on distinct tuples. Indeed, apart from a bounded factor,
they are bounded by the product over pairs of
$\prod_{p\le L^2,\ p\mid h_i-h_j}(1+C_t/p)$. By H\"older it
suffices to bound any fixed positive integer power of one pair's
product on average. Expand it as
$\sum_d b_d\ind_{d\mid h_i-h_j}$ with $b_d\ge0$, supported on
squarefree products of primes up to $L^2$ and
$b_p=(1+C_t/p)^{\text{power}}-1$. Then
$\sum b_d/d=O(1)$ and $\sum b_d\le(\log L)^{O(1)}$, so
\eqref{box} gives the bound even when $d>Y$. Outside the event
that the absolute log tail exceeds $\epsilon$, the products
differ by at most $(e^\epsilon-1)$ times the truncated product.
On that event use Cauchy--Schwarz and the expected cost above.
Letting $Q$, then $z$, tend to infinity and finally $\epsilon$
to zero proves the claim. For $t=1$ the product is one.

\subsection{From arithmetic sums to window moments}

Assign site $i$ to a window $A_i$. For fixed offsets, integration
over $U$ contributes
\[
 \frac1N H(u),\qquad
 H(u)=\int_{\R}\prod_i\ind_{A_i}(x+u_i)\,dx,
 \quad u_i=u(h_i),\quad u_1=0 .
\]
Indeed the first position fixes a bounded representative $x$
relative to $U$ and all relevant displacements are bounded.
Thus \eqref{uniform} summed over offsets gives the limit
\begin{equation}\label{rule}
 \mathcal C\prod_i |A_i|
\end{equation}
for the expected sum over ordered distinct sites in their respective
windows. There are $O(Y^{t-1})$ relevant offset tuples, so uniform
errors vanish since $QY^{t-1}/(NL^t)\to1$. The integral of $\ell$
over $x_2,\ldots,x_t$ is one, by writing it as the length of
$\{y:0\le y+x_i\le1\ \forall i\}$ and integrating first in the
offsets. Integrating $H$ over $u_2,\ldots,u_t$ gives $\prod_i|A_i|$.
\paragraph{A fixed pattern of coincidences.}
Identify repeated indices first. For the $l$ distinct sites left,
a bounded piecewise continuous test $V$ on a fixed box, cut out by
finitely many linear inequalities, gives the limit
$\mathcal C\int V(x_1,\ldots,x_l)\,d\mathbf x$ under the same support
condition. All factors attached to the same site enter
$\mathcal C$ together, so it is independent of the box and the cuts.
Indeed, in \eqref{rule} replace $H$ by the integral over $x$ of
$V(x,x+u_2,\ldots,x+u_l)$. This is Riemann integrable in the
displacements by dominated convergence off a null set. The change
of variables has determinant one. This argument applies before
summing the signed terms, including when only one site remains.

\begin{proof}[Proof of Lemma~\ref{moments}]
Expand each subset as an ordered list divided by its factorial.
Group terms by the pattern of equalities among their entries.
There are only finitely many patterns and \eqref{rule} applies
to each. Empty products are evaluated directly. Different windows
cannot share a site, so the limiting sums factor between disjoint
windows by the factorization of $\mathcal C$.

In $\E Z_A$ only $f_0$ survives. In $Z_A^2$, any site appearing only once forces a coordinate
of an $f_j$ to be evaluated at zero and the term vanishes in
the limit. Identical subsets of size $j$ give $j!$ matchings
and hence $|A|^j\|f_j\|_2^2/j!$. This gives $w_A$.

For $Z_A^2X_A$ first select the prime. We may discard primes
at most $Q^\tau$. The probability of seeing one is $O(Q^\tau/N)$,
each window has $O(Y)$ candidates by the same lattice count
with a translated box, and the divisor bound makes every fixed
product of the sums at most $Q^{o(1)}$. At a larger prime only
the divisor one can contribute. Delete this prime from any subset
containing it. For each remaining subset of size $j$ there were
two choices, now combined in the function
\[
 F_j(v)+F_{j+1}(v,0),
\]
with $F_{k+1}=0$. Its signed mixed derivative is $f_j+Tf_{j+1}$,
again zero on coordinate faces for $j>0$. The same matching
calculation with a separate prime site gives $v_A$, including
the extra factor $|A|$. Reinstating small primes in the resulting
expression has the same negligible cost.

For two windows one may discard primes up to
$Q^{\max(\tau_I,\tau_J)}$ by the same argument. The first
three assertions for $W$ now follow since
$2(\tau_I+\tau_J)<1/2$. For $W^2$ the unmarked expansion is
finite in the limit by $4(\tau_I+\tau_J)<1$. Finally take
a smooth real $G$ supported in $[0,\eps)$ on the nonnegative
axis, with $G(0)=1$ and $\eps=1/16$. Then
\[
 X_J\le1+S_J,\qquad S_J=\sum_{n\in C_J}D_G(n)^2 .
\]
Indeed \eqref{bad} separates any two candidates up to $Q^\eps$
by $\gg N/(Q^\eps L^\kappa)$, larger than the diameter of $J$.
All larger primes contribute one. The unmarked expansion of
$Z_I^2Z_J^2(1+S_J)^2$ has total support at most $2(\tau_I+\tau_J)+4\eps<1$.
Its limit factors as $w_I$ times a finite quantity depending
only on $J$, its family and $G$. Division by $w_Iw_J$ gives
the required independence.
\end{proof}

\subsection{Why the count takes unit steps}

Merge touching intervals of $A$ and ignore isolated endpoints.
For a single point, crossings at distinct endpoints are separated by at
least the minimum distance between distinct endpoints. For two
different points to cross within $\delta$ of each other, the
first must lie relative to $U$ in a fixed bounded interval $B$
containing all swept boundaries. The displacement of the second
from the first must lie within $\delta$ of some endpoint difference $c$.
Small primes in the swept region have probability $o(1)$ as above.
For larger primes dominate the two indicators by
$D_G(n_1)^2 D_G(n_2)^2$. Apply \eqref{rule} with the test
$\ind_B(x)\ind_{\{|u_2-c|\le\delta\}}$, of integral $2\delta |B|$.
The limiting upper bound per difference is
$2\delta|B|(\int_0^\infty G'(v)^2\,dv)^2$.
Summing over the finitely many differences proves the assertion
used in Section~\ref{weights} for each fixed sufficiently small
$\delta$. No uniform limit as $\delta$ shrinks is needed.

\section{An exact count after an empty stretch}\label{short}

We prove \eqref{power}. Throughout this section $a\ge0$ is fixed
and $0<s\le1$. The main issue is the dependence on $s$.
We first find $m$ or more points in a window of length $s$. We then
slide a window of that same length until it contains exactly $m$.
To keep the exponent we must show that the slide spends a fixed
fraction of its time at this count.

\subsection{Choosing the dimension}

Let $\Delta_k(b)=\{t_i>0:\sum t_i<b\}$. In the notation of
\cite[Theorem 3.9 and Lemma 7.1]{Poly},
\[
 M_k=\sup_f k\|Tf\|_2^2/\|f\|_2^2 ,
\]
where $f$ ranges over nonzero symmetric square-integrable functions
on $\Delta_k(1)$, extended by zero. We may use any $k\ge2$ with
$M_k>4(m-1)$. In particular $M_{54}>4.00238$, $M_{41588}>8$ and
$M_k\ge\log k-O(1)$ for large $k$. These are bounds for the
ordinary simplex. The dimension 50 in \cite[Theorem 3.13]{Poly}
uses a different support condition. Choose $C_0$ so that
$M_k\ge\log k-C_0$ for $k\ge2$. Then $k=\lceil\exp(4(m-1)+C_0+1)\rceil$
suffices in general.

Dilation to $\Delta_k(\tau)$ multiplies the quotient by $\tau$.
Since $T$ is bounded by Cauchy--Schwarz, smooth approximation
and the strict margin give a fixed $\tau<1/4$ and a smooth symmetric
$f$ supported compactly inside this simplex with
\begin{equation}\label{excess}
 k\|Tf\|_2^2/\|f\|_2^2>m-1+3\gamma
\end{equation}
for some $\gamma>0$. For $m=1$ a single nonnegative nonzero bump
in dimension one works. For $m=2$ take $\tau=0.2499$ since
$0.2499\cdot4.00238>1$.

Take $I=[-a-1,0)$ and $J=[0,s)$. Fix $\eta>0$ with
$\eta+\tau<1/4$. On $I$ use the alternating family of
Section~\ref{weights} with cutoff $\eta$, independent of $s$. We choose its dimension
later. On $J$ use just $f_k=f$ with cutoff $\tau$. For
$W=Z_I^2 Z_J^2/(w_I w_J)$, Lemma~\ref{moments} gives
\[
 w_J=s^k\|f\|_2^2/k!,\qquad
 \lim_N\E WX_J=s+k\|Tf\|_2^2/\|f\|_2^2,\qquad
 \lim_N\E WX_I=v_I/w_I .
\]
In the middle expression the term $s$ comes from degree $k$
after the prime is set aside. The other term comes from degree
$k-1$ after deletion. The latter gives a fixed excess over $m-1$
even when $s$ is very small.

\subsection{Where the power of the length comes from}

For $0<\delta<1/2$, let $B_\delta$ be the event that two different
prime points in $J$ lie within $\delta s$ of each other or a prime
point lies in its last $\delta s$ units. We claim
\begin{equation}\label{uniforms}
 \limsup_N\E W^2\le C_I s^{-k},\qquad
 \limsup_N\E WX_J^2\le C,\qquad
 \limsup_N\E[W\ind_{B_\delta}]\le C'\delta .
\end{equation}
The constants may depend on $a,m,k,\alpha$ but are independent
of $0<s\le1$ and $\delta$. The last two are also independent
of the family on $I$. Each sample limit is for
fixed $s,\delta$.

In $W^2$ there are four copies of $Z_J$. In every pattern of
coincidences their union has $l\ge k$ different sites since each
copy selects $k$ different candidates. The arithmetic constants
in \eqref{uniform} depend on the pattern and the fixed functions,
independently of the lengths of the windows. The volume in $J$ is
$s^l\le s^k$. Divide by $w_J^2$, of order $s^{2k}$.
There are only finitely many patterns. Bound each limiting
coefficient in absolute value, including those in the fixed
window $I$. The total support per product is $4(\eta+\tau)<1$.

In the other two estimates there are only two copies of $Z_J$.
Before expanding, bound every extra prime indicator by $D_G(n)^2$
for $n>Q^\eps$, with $G(0)=1$ and support below $\eps=1/16$.
For fixed $s$ the smaller primes cost
$O(Q^{\eps+o(1)}/N)=o(1)$ as in Lemma~\ref{moments}, since
$Q/N\sim\log Q$. Both extra sites now run over all candidate
integers. No primality condition remains. The required support
bound is $2(\eta+\tau)+4\eps<1$.
Include coincident extra sites for $X_J^2$ but require distinct
ones for the close pair. Allow either to meet any original site.

Again $l\ge k$. For the last strip one coordinate has available
length $\delta s$. For the close pair, once one coordinate is
fixed the other has at most $2\delta s$. This remains true even if both sites already belong to the
selected subsets. They are still two distinct free coordinates
after identifications, so integrate one of them last.
The restricted volume in $J$ is at most
$2\delta s^l$ in either case. Apply the signed volume
calculation following \eqref{rule} to every pattern. Summing the
patterns in $I$ first gives exactly $w_I$, which cancels.
Now bound the remaining coefficients in absolute value and
divide by $w_J$. This proves \eqref{uniforms}.

\subsection{Sliding without shortening the window}

By Cauchy--Schwarz,
\[
 \E WX_J\le(m-1)\E W+
       (\E WX_J^2)^{1/2}(\E[W\ind_{\{X_J\ge m\}}])^{1/2}.
\]
Since $\E W\to1$, the left side minus $(m-1)\E W$ has limit
greater than $3\gamma$ by \eqref{excess}. Squaring and using
\eqref{uniforms} gives a lower limit of at least
$b=9\gamma^2/C$ for the last weighted mass. Both $\gamma$ and $C$
are independent of $s$ and of the family on $I$.
Choose that family so $v_I/w_I<b/4$, then choose
$\delta$ with $C'\delta<b/4$. Let $E$ be the event that $I$ is
empty, $J$ has at least $m$ points and $B_\delta$ fails.
Then $\liminf_N\E[W\ind_E]\ge b/2$, giving
$\liminf_N\Prob(E)\ge b^2s^k/(4C_I)$ by \eqref{uniforms}.

On $E$ let $x$ be the $m$th point in $J$, measured from $U$.
Slide $[u-s,u)$ with $x+\delta s/4<u<x+\delta s/2$.
Since $x\le s-\delta s$, we have $u-s\le-\delta s/2$ and
$[u-s-a,u-s)\subset[-a-1,0)=I$. The first $m$ points stay inside,
separated by at least $\delta s$. Neither end comes within $\delta s/4$
of them. No further point enters even up to $u+\delta s/4$, since
this is less than both $s$ and $x+\delta s$.
Write $F$ for the strengthened event with $\eta=\delta/4$.
Integrating over $0\le u\le s$ and using translation invariance gives
$s\Prob(F)\ge(\delta s/4)\Prob(E)$. Cancel $s$ to obtain \eqref{power}.

\section{From empty windows to Poisson counts}\label{empty}

Starting at a random place on the circle gives more weight to
long gaps than starting at a random point of the sequence.
We will need both choices. For a uniform prime point $y_i$ let
$Y_A$ count the other prime points in $y_i+A$. The anchor $y_i$
is always excluded. For short write $X_s=X_{[0,s)}$ and
$Y_s=Y_{(0,s]}$. Only the latter convention matters at exact
ties with a prescribed distance.

\subsection{Bounds at all fixed orders}

\begin{lemma}\label{factorial}
If $a=|A|>0$, then for each fixed $j\ge1$,
\begin{align*}
 \limsup_N \E\binom{X_A}{j}&\le (2a)^j,\\
 \limsup_N \E\binom{Y_A}{j}&\le
       \min\{(4a)^j,\,2(j+1)(2a)^j\}.
\end{align*}
\end{lemma}
\begin{proof}
For $d$ different sites take $D_F^2$ with $F$ obtained as in
Section~\ref{weights} from a smooth $f$ of integral one supported
inside $\Delta_d(b)$. At prime tuples with entries larger than
$Q^b$ the square equals one. Its density constant in \eqref{uniform}
is $\int f^2$. The infimum is $d!/b^d$, by Cauchy--Schwarz and
smooth approximation to the constant density on the simplex.

For ordinary translates use $d=j$ and let $b\uparrow1/2$ after
the sample limit. For anchored counts translate a unit interval
and sum over anchors inside it. Each possible anchor has probability
$1/N$ of inclusion. The other $j$ coordinates relative to the
anchor contribute volume $a^j$ by \eqref{rule}. Keep the anchor
prime and take $d=j$, $b\uparrow1/4$, or include the anchor in
the square and take $d=j+1$, $b\uparrow1/2$. In each calculation
divide by $j!$, since only neighbors are permuted.

The true tuples discarded at small primes contribute
$O_A(Q^b(\log Q)^j/N)=o(1)$ for fixed $j$. Indeed each small
prime has $O_A(\log Q)$ possible neighbors per coordinate by
\eqref{box}. For ordinary counts the permitted starting length
is bounded, and for anchored counts the normalization is $1/N$.
\end{proof}

Let $V_N(s)=\Prob(X_s=0)$. Combining the two counting methods
gives the following bounds for $0<s\le1$.
\begin{equation}\label{bracket}
 1-s+c_*s^{54}\le\liminf_N V_N(s)
 \le\limsup_N V_N(s)\le 1-s+2s^2 .
\end{equation}
Here the upper bound follows by integrating the anchored first moment. For the lower bound use
$V_N(s)=1-s+\E(X_s-1)_+\ge 1-s+\Prob(X_s=2)$ and \eqref{power}
with $a=0$.

\subsection{A one-sided test for the exponential law}

Keep each point independently with probability $p$, $0<p\le1$.
For the anchored test, leave the anchor out. Put
\[
 F_{N,p}(s)=\E(1-p)^{X_s},\qquad H_{N,p}(s)=\E(1-p)^{Y_s},
 \qquad 0^0=1 .
\]
For $p=1$ these are respectively $V_N(s)$ and the fraction of
clockwise gaps longer than $s$. For $0\le s\le N$,
\begin{equation}\label{balance}
 F_{N,p}(s)=1-p\int_0^s H_{N,p}(t)\,dt,\qquad
 p\int_0^N H_{N,p}(t)\,dt=1-(1-p)^N .
\end{equation}
To see this, extend an interval leftward from a uniform right
endpoint. At each entry the weight drops by $p$ times its previous
value. Integrate over the right endpoint. When a point enters at
length $t$, the previous contents are the points to its right
within $t$, up to endpoints of measure zero. Each entering point
contributes with factor $1/N$. At length $N$ all points are inside.
This is a finite-circle version of the change between a uniform
location and a typical point (see \cite[Chapter 9]{LP}).
Since $H_{N,1}(t)\ge1-\E Y_t$, the first anchored bound in
Lemma~\ref{factorial} at $j=1$ and Fatou's lemma give
$\liminf_N\int_0^s H_{N,1}(t)\,dt\ge\int_0^s(1-4t)\,dt=s-2s^2$.
This proves the upper bound in \eqref{bracket}.

\begin{proposition}\label{oneside}
For fixed $p$, convergence $F_{N,p}(s)\to e^{-ps}$ for every
fixed $s>0$ is equivalent to
\begin{equation}\label{palm}
 \liminf_N H_{N,p}(t)\ge e^{-pt}
 \qquad\text{for every rational }t>0 .
\end{equation}
If \eqref{palm} holds for $p=1-2^{-j}$, $j=1,2,\ldots$, then
$\Prob(X_s=m)\to e^{-s}s^m/m!$ for every fixed $s>0$ and $m\ge0$.
\end{proposition}
\begin{proof}
Extend $H_{N,p}$ by zero past $N$. By monotonicity we can use
rationals decreasing to any $t>0$ in \eqref{palm}. Hence
\[
 D_{N,p}=p\int_0^\infty(e^{-pt}-H_{N,p}(t))_+\,dt\longrightarrow0
\]
by dominated convergence. The integral with the opposite sign
inside the positive part is $D_{N,p}-(1-p)^N$ by \eqref{balance}.
Thus $\sup_{s\le N}|F_{N,p}(s)-e^{-ps}|\le D_{N,p}$ for $s\ge0$.
Conversely, bound $H_{N,p}(t)$ between the averages over
$[t,t+h]$ and $[t-h,t]$. Evaluate both by \eqref{balance},
let $N\to\infty$, then $h\downarrow0$.

For a finite mesh with $T=Mh\le N$, the deficit satisfies
\[
 D_{N,p}\le e^{-pT}+ph+
 ph\sum_{j=1}^M(e^{-pjh}-H_{N,p}(jh))_+ .
\]
Indeed use the right endpoint for $H$ on each subinterval. The
drops of the exponential sum to at most one, and its integrated
tail after multiplication by $p$ is $e^{-pT}$.

For the second assertion the laws of $X_s$ are tight since
$\E X_s=s$. The generating function of any subsequential limit
agrees with $\exp(s(z-1))$ at all $z=2^{-j}$. These accumulate
inside the unit disk, so the identity theorem fixes every coefficient.
\end{proof}

Even the case $p=1$ has consequences for close pairs. Write $R_N(t)$
for the number of ordered distinct prime pairs at circular distance
at most $t$, divided by $N$. For $N>2t$,
\[
 H_{N,1}(t)=1-R_N(t)/2+\E(Y_t-1)_+,\qquad
 0\le\E(Y_t-1)_+\le\E\binom{Y_t}{2}.
\]
Under \eqref{palm} at $p=1$, the proof above gives $H_{N,1}(t)\to e^{-t}$.
It would follow that
\[
 2(1-e^{-t})\le\liminf_N R_N(t)\le\limsup_N R_N(t)
 \le 2(1-e^{-t})+32t^2 .
\]
This would give the predicted leading coefficient at small $t$,
with $N$ tending to infinity first. It leaves an error for fixed $t$.

\subsection{What is needed for joint counts}

For several disjoint windows we must also control how their
counts depend on each other. Here is a stronger sufficient test.
Suppose that for every finite union $A$ of bounded intervals
to the left of zero, allowing an endpoint at zero,
\begin{equation}\label{holes}
 \liminf_N\Prob(Y_A=0)\ge e^{-|A|}.
\end{equation}
Then all fixed correlations have the Poisson limit. This is
conditional on \eqref{holes}. The passage from avoidance to the
point process is the principle of R\'enyi's theorem
\cite[Theorems 6.10--6.11]{LP}. We give the details for these limits.

By translation put a target window $B$ in $[0,T)$. Sweep through
$B$ from left to right, skipping its holes, and then continue along
$[T,T+R)$. Set $C=B\cup[T,T+R)$, $C_t=C\cap[0,t)$ and
$V_N(B)=\Prob(X_B=0)$. For $N>T+R$, counting first hits gives
\begin{align*}
 1-V_N(B)&=\int_B\Prob(Y_{C_t-t}=0)\,dt,\\
 V_N(B)-V_N(C)&=\int_T^{T+R}\Prob(Y_{C_t-t}=0)\,dt.
\end{align*}
A first hit at $y_i$ at coordinate $t$ requires starting at
$y_i-t$ with the earlier coordinates empty. The change of variables
has absolute derivative one. In the first integral the swept length
increases at unit speed on $B$. Fatou's lemma gives
$\limsup_N V_N(B)\le e^{-|B|}$. In the second the earlier length
is $|B|+t-T$. Since $V_N(C)\ge0$, we get
$\liminf_N V_N(B)\ge e^{-|B|}(1-e^{-R})$. Now let $R\to\infty$.

Partition any fixed disjoint windows into cells of lengths at
most $\delta$. Inclusion-exclusion on their unions gives convergence
of the joint empty-cell indicators. By Lemma~\ref{factorial} the
limiting upper probability of a cell with two or more points is at
most $4\sum |I|^2=O(\delta)$, summed over cells $I$. The Poisson
process has the same vanishing collision bound. Let $\delta\downarrow0$
to obtain joint count convergence. Bounds one order higher give
uniform integrability of each fixed mixed factorial moment.
For correlations, place the first point in a translated unit interval
and test the other points relative to it. Each anchor is included
with probability $1/N$. Box approximation on a bounded enlargement
of the interval now gives the Lebesgue limit for continuous compactly
supported tests of the differences.

\section{A finite test for the missing estimate}\label{test}

Ordinary inclusion-exclusion can have a large truncation error
when the mean count is large. We randomize the truncation order.
This gives an error decreasing geometrically with the degree once
the sample limit has been taken. We then identify which terms
the one-prime estimates leave behind.

\subsection{Testing for zero with a polynomial}

Use a fixed window $A$ of length $a>0$ and a retention probability
$0<p\le1$. Given $Y_A$, let $B$ have distribution $\mathrm{Bin}(Y_A,p)$,
so $\Prob(B=0)=\E(1-p)^{Y_A}$. Choose
\[
 \frac{2pa}{1+2pa}<r<1,\qquad J\sim{\rm Bin}(k,1-r),\qquad
 P_k(n)=\sum_{j=0}^k(-1)^j\Prob(J\ge j)\binom nj .
\]
For $n=0$ the polynomial equals one. At positive integers the
alternating binomial sum gives
$P_k(n)=\E[(-1)^J\binom{n-1}J]$. Thus on nonnegative integers
\[
 L_k(n)=(1-n)P_k(n)^2\le\ind_{\{n=0\}}\le P_k(n)^2=U_k(n).
\]

\begin{lemma}\label{poly}
For every $k$,
$\limsup_N \E[U_k(B)-L_k(B)]\le C_{a,p,r}r^k$.
The bound holds also with $B$ replaced by a Poisson variable of
mean $pa$.
\end{lemma}
\begin{proof}
We use the Meixner identity
\begin{equation}\label{meix}
 \sum_{n\ge1}r^{n-1}P_k(n)^2=\frac{r^k}{1-r}.
\end{equation}
Indeed for $n\ge1$, summing $P_k(n)z^k$ over $k\ge0$ gives
$(1-z)^{n-1}/(1-rz)^n$ by the binomial formula
(see also \cite{DL}). Multiply two such series at $z,w$ and sum
with weights $r^{n-1}$ near zero. The geometric sum is
$1/((1-r)(1-rzw))$. Take the coefficient of $z^kw^k$.

Pass to any subsequential limit $B_\infty$. Tightness and convergence
of polynomial expectations along the subsequence follow from
Lemma~\ref{factorial} at the next higher order. Choose
$2pa/(1+2pa)<u<r$. Since thinning multiplies the $j$th factorial
moment by $p^j$, nonnegative summation gives
\[
 \E u^{-B_\infty}\le
 2\sum_{j\ge0}(j+1)\big(2pa(u^{-1}-1)\big)^j
 =\frac{2}{(1-2pa(u^{-1}-1))^2}.
\]
The mass at $n$ is thus at most a constant times $u^n$.
Use \eqref{meix} and $\sup_{n\ge1}nu^n/r^{n-1}<\infty$ to bound
the expectation of $nP_k(n)^2$. This proves the assertion for
every subsequential limit. The same exponential moment is finite
for a Poisson variable.
\end{proof}

For a fixed count $m$, an upper polynomial is
$\binom nm P_k(n-m)^2$. Multiply it by $m+1-n$ for a lower one.
Both vanish at integers $0\le n<m$ and equal one at $m$.
The same proof absorbs the extra polynomial in $n$ since $u<r$.
The lower polynomial then has degree $m+2k+1$.

\subsection{The two remaining prime errors}

Return to zero counts. Write $d=2k+1$ and
$L_k(n)=\sum_{j=0}^d c_j\binom nj$, with $c_j$ the $j$th
forward difference at zero. For a function $\Psi$ of $j+1$ sites set
\[
 \mathcal A_j[\Psi]=\frac{1}{Nj!}
 \sum_{\substack{1\le n_0,\ldots,n_j\le Q\\\text{all distinct}}}
 \Psi(n_0,\ldots,n_j)
 \prod_{i=1}^j\ind_A\big(N\fr{(n_i-n_0)\alpha}\big).
\]
With $P(n)=\ind_{\{n\ {\rm prime}\}}$, the product of the $j+1$
prime indicators gives $\E\binom{Y_A}j$ under this operation.

Fix $0<b<1/(4(d+1))$. Choose a smooth real $g$ supported below
$b$ on the nonnegative axis with $\int_0^\infty g'(v)^2\,dv=1$.
Define
\[
 D(n)=D_g(n)^2,\qquad R(n)=P(n)-D(n),\qquad B_z(n)=D(n)+zR(n).
\]
Here $D$ matches the prime density on average. It need not dominate
primes pointwise. Indeed $g(0)^2\le b$ by Cauchy--Schwarz.
The normalization comes from the repeated coordinate calculation
in Section~\ref{arith}, independently of $g(0)$.

Under $\mathcal A_j$ the all-$D$ product and every product with
one factor replaced by $P$ tend to $a^j/j!$. The unit-interval
anchor calculation in Lemma~\ref{factorial} applies whether the
prime is at the anchor or at a neighbor. Total support is at most
$2b(j+1)<1$ without a prime and $2bj<1/2$ with one.
Thus every term with one $R$ and all other factors $D$ tends to zero.
Taylor expansion with integral remainder for
$\prod_{i=0}^j B_z(n_i)$ from zero to one gives
\begin{align}
 \mathcal E_{N,k}(A,p)
 &=2\sum_{j=1}^d c_j p^j
    \sum_{0\le i<l\le j}\int_0^1(1-z)
      \mathcal A_j\left[R(n_i)R(n_l)
      \prod_{h\ne i,l} B_z(n_h)\right]\,dz,\label{error}\\
 \E L_k(B)&=\E L_k({\rm Pois}(pa))+\mathcal E_{N,k}(A,p)+o(1).
 \nonumber
\end{align}
Each unordered pair occurs twice upon differentiation. The powers
$p^j$ come from thinning the neighbors only. The constant terms
sum to $\sum_{j=0}^d c_j(pa)^j/j!$, the Poisson expectation above. The error $o(1)$ is
for fixed $A,p,k,g$.

By Lemma~\ref{poly}, the difference between \eqref{error} and
$\E(1-p)^{Y_A}-e^{-pa}$ has absolute limit superior $O_{a,p,r}(r^k)$.
Consequently the anchored lower bound for $A,p$ is equivalent to
\begin{equation}\label{open}
 \liminf_{k\to\infty}\liminf_{N\to\infty}\mathcal E_{N,k}(A,p)\ge0 .
\end{equation}
One may choose $g$ separately at each degree. Use $A=(0,t]$ for
\eqref{palm}, and unions to the left of zero with $p=1$ for
\eqref{holes}. The interpolated factors in \eqref{error} still
contain prime indicators. Thus the two selected sites are not the
only primality tests. Bounding the combined signed expression in
\eqref{open} remains open.

\appendix
\section{Why a weight of fixed mean has a cost}\label{barrier}

One might try to keep $\E Z_A$ near one and force
$\E X_A Z_A^2$ to zero with bounded $\E Z_A^2$.
Here is the exact obstruction within Lemma~\ref{moments}.
Write $s=|A|>0$, fix $0<\tau<1/4$, set $f_0=1$, and abbreviate
$w=w_A$, $v=v_A$.

\begin{proposition}
Over the profiles of degree at most $k$,
\[
 \inf v=\frac{s}{\sum_{j=0}^k(\tau/s)^j}.
\]
Over all finite degrees the infimum is $(s-\tau)_+$.
Even when $s\le\tau$, any sequence with $v\to0$ has $w\to\infty$.
\end{proposition}
\begin{proof}
Write $e_j=f_j+Tf_{j+1}$. By telescoping,
$1=\sum_{j=0}^k(-1)^j\int e_j$, with the degree-zero integral
equal to the scalar. Apply Cauchy--Schwarz with weights $s^j/j!$
and simplex volumes $\tau^j/j!$. This gives the lower bound for
$v=s\sum_j(s^j/j!)\|e_j\|_2^2$. Equality in the square-integrable
class uses the constants
\[
 e_j=(-1)^j j!s^{-j}\bigg/\sum_{i=0}^k(\tau/s)^i
 \quad\text{on }\Delta_j(\tau).
\]
Approximate in each positive degree by symmetric smooth functions
supported in the interior, rescale all the $e_j$ to restore the
constraint, and solve backwards for $f_j$. Integration preserves
smooth interior support in positive degrees. This gives the infimum
in the stated class. Letting $k$ increase proves the second formula.

If $v\to0$ with $w$ bounded on a subsequence, extend the profiles
by zero above their degrees. Take a weak limit in the Hilbert
direct sum with squared norm $w$. Each fixed-degree integration
operator has norm at most $\sqrt\tau$. The limit still has
$f_0=1$ and satisfies $f_j=-Tf_{j+1}$ for every $j$.

Suppose all positive degrees vanish outside $\sum t_i\le b$,
initially with $b=\tau$. On $\sum t_i>b-s/2$, the last $n$
variables in $f_j=(-T)^n f_{j+n}$ have available volume at most
$(s/2)^n/n!$. Cauchy--Schwarz in those variables, then integration
in the first $j\ge1$, gives
\[
 \int_{\sum t_i>b-s/2}|f_j|^2
 \le\frac{(s/2)^n}{n!}\|f_{j+n}\|_2^2
 \le\frac{w_*}{s^j}\frac{(j+n)!}{n!}\,2^{-n},
\]
where $w_*$ bounds the squared norms. For fixed $j$ this tends
to zero. Repeat the decrease of $b$ by $s/2$ finitely many times.
All positive degrees vanish, contradicting $f_0=-Tf_1=1$.
\end{proof}

Section~\ref{weights} instead controls $v/w$ and allows the mean
before squaring to vanish. This is why the obstruction is consistent
with Theorem~\ref{main}.

\end{document}